\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx}
\usepackage[a4paper,top=29mm,bottom=28mm,left=32mm,right=32mm,
            headheight=23pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{fancyhdr,titlesec,xcolor}
\definecolor{ink}{HTML}{17384C}
\definecolor{rulecolor}{HTML}{A0B2BA}
\definecolor{link}{HTML}{174D69}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  pdfauthor={Wen Zhang},pdftitle={New divisor prefix sums in every dyadic interval},
  pdfsubject={A quantitative bound for the first question of Erdos problem 468},
  bookmarksnumbered=true]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.55em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection.}{.55em}{}
\titlespacing*{\section}{0pt}{3ex plus .5ex minus .4ex}{1.2ex}
\titlespacing*{\subsection}{0pt}{2.3ex plus .3ex minus .2ex}{.75ex}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem*{corollary}{Corollary}
\newcommand{\G}{\mathcal G}
\newcommand{\Rset}{\mathcal R}
\newcommand{\Pset}{\mathcal P}
\newcommand{\Wset}{\mathcal W}
\newcommand{\Cset}{\mathcal C}
\newcommand{\Eset}{\mathcal E}
\newcommand{\Bad}{\mathcal B_{\mathrm{reg}}}
\newcommand{\pr}{\mathbb P}
\newcommand{\N}{\mathbb N}
\newcommand{\Dplus}{\widetilde D}
\newcommand{\dc}{d_j^*}
\newcommand{\step}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}
\DeclareMathOperator{\lcm}{lcm}
\author{Wen Zhang}
\begin{document}
\thispagestyle{plain}
\begin{center}
 {\LARGE\bfseries\color{ink} New divisor prefix sums\\[3pt] in every dyadic interval\par}
 \vspace{.8em}
 {\large Wen Zhang\par}
 \vspace{.5em}
 {\small\scshape The first question of Erd\H{o}s problem 468\par}
\end{center}
\vspace{.6em}

\begin{quotation}\small
\noindent\textbf{Abstract.}
There exist absolute constants \(c_1,c_2>0\) such that, for every
sufficiently large real \(t\), the interval \([t/2,t]\) contains at least
\(t\exp(-c_2\sqrt{\log t\,\log\log t})\) distinct integers \(n\), each
with at least \(c_1(\log t\,\log\log t)^{1/6}\) new divisor prefix sums.
For each positive integer \(n\), list its divisors greater than \(1\)
in increasing order. A nonempty prefix sum is new at \(n\) if it has
never occurred at a smaller integer.
We vary two primes independently and use a weighted
sum of greatest common divisors to bound the number of prime pairs
for which a chosen sum occurs earlier.
\end{quotation}

\medskip
\noindent
For a positive integer \(n\), write \(1<d_1<\cdots<d_s\) for its divisors
other than \(1\). Put
\[
 D_n=\{d_1+\cdots+d_i:1\le i\le s\},\qquad
 a(n)=\left|D_n\setminus\bigcup_{1\le m<n}D_m\right|.
\]
Thus \(D_1=\varnothing\). For example, \(D_{12}=\{2,5,9,15,27\}\).
The values \(2\) and \(5\) have appeared earlier, so \(a(12)=3\).
Erd\H{o}s and Graham ask about the size of this set difference
\cite[p.~93]{EG}. Write \(M(X)=\max_{1\le n\le X}a(n)\).
All logarithms are natural.

\step{Related work}
Vinnor~\cite[Theorem~1.5]{vinnor} proves \(M(X)\gg\log_3 X/\log_4 X\)
for all sufficiently large \(X\), where \(\log_j=\log^{\circ j}\).
We improve this to \(M(X)\gg(\log X\,\log\log X)^{1/6}\).
For every sufficiently large real \(t\), at least
\(t\exp(-c_2\sqrt{\log t\,\log\log t})\) distinct integers \(n\in[t/2,t]\)
satisfy \(a(n)\ge c_1(\log t\,\log\log t)^{1/6}\), for absolute
\(c_1,c_2>0\). Goldbach's Lean verification covers only our earlier
unboundedness theorem~\cite{Zhang}.

\clearpage
\pdfbookmark[1]{The interval theorem}{statement}
\section*{The interval theorem}

\begin{theorem}\label{thm:main}
There are absolute constants \(c_1,c_2>0\) such that for every sufficiently
large real \(t\), on writing \(\Lambda(t)=\sqrt{\log t\,\log\log t}\), one has
\begin{equation}\label{eq:claim}
 \#\{n\in\N:t/2\le n\le t,\ a(n)\ge c_1\Lambda(t)^{1/3}\}
 \ \ge\ t\exp(-c_2\Lambda(t)).
\end{equation}
\end{theorem}

\begin{corollary}
For all sufficiently large \(t\),
\(\displaystyle M(t)\gg(\log t\,\log\log t)^{1/6}\).
\end{corollary}

\section{Why vary a second prime?}\label{sec:idea}

Our witnesses have a fixed factor and two variable primes. We make the
last few prefix sums so large that, apart from rare exceptions, any
earlier integer giving one of them must contain many primes from a
chosen set. We omit the class \(1\bmod31\) from this set of large
primes and use the powers \(p^{30}\) in the fixed factor. This keeps
the chosen primes out of one another's divisor sums, since every
prime factor of \(1+p+\cdots+p^{30}\) is \(31\) or \(1\bmod31\).
The auxiliary prime \(r\) lets us vary one coefficient of the collision
equation. Each possible common divisor of the two coefficients then
restricts \(r\) to a residue class. A weighted sum of their gcds shows
that almost all candidate prime pairs avoid every collision.

Add \(1\) to all sums, writing \(\Dplus_m=\{1+s:s\in D_m\}\).
This preserves all comparisons. To obtain a shifted prefix at \(m\),
remove the largest divisors \(m/i\) from the full sum \(\sigma(m)\).
The \emph{removed denominators} \(i\) form an initial segment of
the divisors of \(m\) in increasing order. Let \(w\) be their reciprocal
sum, possibly zero. If \(m=bq\) with \(q\) prime, \(q\nmid b\), and
all removed denominators below \(q\), each divides \(b\). Hence
\begin{equation}\label{eq:factor}
 \sigma(m)-mw=\sigma(b)+q\bigl(\sigma(b)-bw\bigr).
\end{equation}
This holds even for \(b>q\). For \(m=12=4\cdot3\), deleting \(12,6\)
gives \(w=1+1/2\) and leaves \(1+2+3+4=7+3(7-4w)=10\).

Take \(n=BrP\) with \(B\) fixed and \(r,P\) independently varying
primes. A match with \eqref{eq:factor} gives
\(\alpha P=\beta q+\Delta\), with \(\alpha\) linear in \(r\).
For \(n\le N\), the range \(q\le N/b\) can exceed the length of the
\(P\)-interval by more than any fixed power of \(\log N\).
A logarithmic sieve saving alone cannot cover this cost.
Writing \(g=\gcd(\alpha,\beta)\), we can restrict \(q\) to one
class modulo \(h=\alpha/g\). The bound for the number of possible
\(P\)'s is then proportional to \(g/b\). For large \(g/b\) we use \(h\mid\alpha\) to count \(r\).
The primes forced on \(b\) make these matches sparse.
The order of the removed denominators rules out the diagonal case.

\clearpage
\section{The fixed factor}\label{sec:base}

Throughout, \(y\) is a sufficiently large integer. Set
\[
 L=\log y,\quad K=\lfloor y^{1/3}\rfloor,\quad
 Q=\lfloor y^{3/8}\rfloor,\quad u=y^{3/4},\quad z=y^{77/100}.
\]
Write \(H_j=\sum_{i=1}^j 1/i\), \(H_0=0\), and \(E=\lcm(1,\ldots,Q)\).
We use \(\log E=O(Q)\). Throughout, \(p\) denotes a prime and
\(\pr\) is the set of primes. Define
\[
 \G=\{p:u<p\le y,\ p\not\equiv1\pmod {31}\},\qquad
 G(v)=\prod_{\substack{p\in\G\\p\mid v}}p\quad(v\in\mathbb Z,\ v\ne0).
\]
We will force \(G(b)\) to be large while keeping the common factors of
\(B\) and \(\sigma(B)\) small. To this end set
\begin{equation}\label{eq:B}
 B=\prod_{p\le u} p^{2\lfloor L/\log p\rfloor}
       \prod_{p\in\G}p^{30},\qquad S=\sigma(B),\qquad R=S/B .
\end{equation}
Since \(Q\le u\), every integer up to \(Q\) divides \(B\), so \(E\mid B\).
For every prime \(p\) the exact power \(p^{v_p(B)}\) is at most \(y^{30}\).
Put \(C=33\).

\begin{lemma}\label{lem:base}
Write \(W(x)=\prod_{p\le x}(1-1/p)^{-1}\) and
\(W_B=\prod_{p\mid B}(1-1/p)^{-1}\). Then
\begin{equation}\label{eq:abund}
 B\le S\le e^{Cy},\qquad
 R=W_B(1+O(1/y))=(r_0+o(1))L,\qquad
 r_0=e^\gamma(3/4)^{1/30},
\end{equation}
where \(\gamma\) is Euler's constant. For \(1\le j\le K\) put
\(J_j=BH_j\) and \(\dc=\gcd(S,J_j)\). Uniformly in \(j\),
\begin{equation}\label{eq:content}
 \log\gcd(B,S)=O(u),\qquad \log \dc=O(u).
\end{equation}
\end{lemma}

\begin{proof}
We use the prime number theorem, its fixed-modulus version
\cite{Davenport}, and Mertens' product theorem \cite{Mertens}.
The small-prime part \(B_0=\prod_{p\le u}p^{2\lfloor L/\log p\rfloor}\)
has \(\log B_0\le 2L\pi(u)=O(u)\). Thus
\(\log B\le(30+o(1))y\), and \(S\le B(1+\log B)\) gives the stated bound.

For \(p\mid B\) the relative factor in passing from \(W_B\) to \(R\)
is \(1-p^{-v_p(B)-1}\). For \(p\le\sqrt y\), writing
\(e=\lfloor L/\log p\rfloor\), we have \(p^{e+1}>y\) and
\(p^{-2e-1}<p/y^2\). For \(p>\sqrt y\) the loss is at most \(p^{-3}\).
The sum of these losses is \(O(1/y)\), even when summed over integers.
For fixed \(0<\delta<1\), partial summation gives
\[
 \sum_{\substack{y^\delta<p\le y\\p\equiv1\ (31)}}\frac1p
   =\frac1{30}\log(1/\delta)+o(1).
\]
Consequently the omission of this class above \(u\) multiplies
\(W(y)\sim e^\gamma L\) by \((3/4)^{1/30}+o(1)\).

For \(p\in\G\), a prime divisor of \(1+p+\dots+p^{30}\)
is either \(31\) or a prime modulo which \(p\) has order \(31\).
In the latter case it is \(1\bmod 31\). Hence the product
\(B_1=B/B_0\) is coprime to \(\sigma(B_1)\). By multiplicativity,
\(\gcd(B,S)\le B_0\sigma(B_0)=\exp(O(u))\).
Finally \(J_j\mid B(EH_j)\), and \(EH_j\) is a positive integer
of logarithm \(O(Q)\). This proves \eqref{eq:content}.
\end{proof}

We will use the two strict inequalities
\begin{equation}\label{eq:margins}
 e^\gamma-r_0+\tfrac13<\tfrac38,\qquad
 r_0-\tfrac13> e^\gamma(77/100)^{29/30}.
\end{equation}
Indeed \((3/4)^{1/30}>0.99\), \((77/100)^{29/30}<0.78\),
and \(5/3<e^\gamma<2\), the last bounds following already from
\(H_{10}-\log 11<\gamma<H_{10}-\log 10\).

\clearpage
\section{Choosing the primes}\label{sec:choose}

Put
\begin{equation}\label{eq:scale}
 \begin{gathered}
 Z=\lceil e^{4Cy}\rceil,\qquad Y=e^{16Cy},\qquad N=4BZX,\\
 10^3C^2 y^2/L\ \le\ \log X\ \le\ 10^4C^2 y^2/L .
 \end{gathered}
\end{equation}
We allow real \(X\) throughout this range. In particular \(Z<Y<X\),
\(\log N\asymp y^2/L\), \(N/X\le e^{6Cy}\), and
\(\log\log N=O(L)\). Every estimate below is uniform in \(X\)
and in the indicated indices. The notation \(\exp(o(z))\) in an
upper bound means a factor at most \(\exp(\varepsilon(y)z)\) for a
function \(\varepsilon(y)\to0\) independent of those indices.
In particular, factors polynomial in \(y\) and factors
\(\exp(O(u))\) are of this size.

Take primes in the intervals
\[
 r\in\Rset=\pr\cap(\sqrt2 Z,2Z],\qquad
 P\in\Pset=\pr\cap(\sqrt2 X,2X].
\]
Every prime factor of \(B\) is at most \(y\), and
\(y<r\le2Z<\sqrt2 X<P\). Thus \(B,r,P\) are pairwise coprime and
\(\sigma(n)=S(r+1)(P+1)\) for \(n=BrP\).
Since \(K+1\le Q\), every \(i\le K+1\) divides \(B\).
The largest \(K+1\) divisors of \(n\) are therefore \(n/i\) for
\(1\le i\le K+1\). Removing the largest \(j\) leaves \(n/(j+1)>1\)
as the last term. This gives \(K\) distinct shifted prefixes
\begin{equation}\label{eq:targets}
 \begin{aligned}
 T_j(r,P)&=\sigma(n)-nH_j=S(r+1)+\alpha_j(r)P,\\
 A_j&=S-J_j,\qquad \alpha_j(r)=A_jr+S .
 \end{aligned}
\end{equation}
By \eqref{eq:abund}, \(R>2\) and \(H_K\le L/3+1<R/2\). Thus \(A_j>S/2>B\), giving
\begin{equation}\label{eq:coeff}
 BZ<\alpha_j(r)\le 3SZ<Y,\qquad
 \frac{T_j(r,P)}{n}\ge R-H_K\ge(r_0-1/3+o(1))L .
\end{equation}

A \emph{collision} is a quadruple \((r,P,j,m)\) in the above ranges
with \(1\le m<n\) and \(T_j(r,P)\in\Dplus_m\). We first discard a
small set of \(r\)'s, independently of \(P\), \(m\), and the cut
in the prefix at \(m\).

\begin{lemma}\label{lem:good}
Let \(\tau\) count positive divisors and \(\omega\) distinct prime factors.
Let \(\Rset_*\) be the set of primes \(r\in\Rset\) such that
\begin{equation}\label{eq:good}
  \tau\bigl(\alpha_j(r)/\dc\bigr)\le \exp(y^{1/10})
  \quad\text{for every }1\le j\le K.
\end{equation}
Then \(\#(\Rset\setminus\Rset_*)=o(Z/\log Z)\). For every
\(r\in\Rset_*\) and every such \(j\), writing \(\alpha=\alpha_j(r)\),
\begin{equation}\label{eq:goodconseq}
 \max\{\tau(\alpha),G(\alpha),\gcd(\alpha,J_j)\}\le\exp(o(z)).
\end{equation}
\end{lemma}

\begin{proof}
Fix \(j\). Since \(\gcd(A_j,S)=\dc\), the coefficients of
\(\alpha_j(r)/\dc\) are coprime. Thus divisibility by \(d\)
selects at most one residue class of \(r\bmod d\). Indeed any prime
common to \(d\) and the leading coefficient would preclude a solution.
Integers in one class are at least \(d\) apart, so at most
\(\lfloor Z/d\rfloor+1\) lie in \([Z,2Z]\). Pairing complementary divisors gives
\[
 \sum_{Z\le r\le2Z}\tau(\alpha_j(r)/\dc)
 \le 2\sum_{d\le\sqrt{3SZ}}(Z/d+1)\ll Zy ,
\]
as \(\sqrt{3SZ}<Z\). Summing over \(j\) therefore gives
\[
 \#(\Rset\setminus\Rset_*)\ll KZy\exp(-y^{1/10})=o(Z/\log Z).
\]

For \(f=\alpha/\dc\), condition \eqref{eq:good} gives
\(2^{\omega(f)}\le\tau(f)\le\exp(y^{1/10})\).
Now \(\tau(\alpha)\le\dc\tau(f)\), \(G(\alpha)\le\dc y^{\omega(f)}\),
and
\[
 \gcd(\alpha,J_j)\le\dc\,(EH_j)\gcd(f,B)
 \le\dc\,(EH_j)y^{30\omega(f)} .
\]
Use \eqref{eq:content} and \(u+Q+y^{1/10}L=o(z)\).
\end{proof}

\clearpage
\section{What a collision forces}\label{sec:force}

The scale \(\log X\asymp y^2/L\) makes the cost of excluding integers
with no prime factor above \(Y\) small even after accounting for
\(N/X=4BZ\). To control the remaining divisor sums put
\[
 V(m)=\sum_{\substack{p>y\\p\mid m}}\frac1p,\qquad
 F(m)=W(y)\prod_{\substack{p>y\\p\mid m}}(1-1/p)^{-1}.
\]
Expanding the product for \(F(m)\) gives the reciprocal of each
integer supported on the allowed primes exactly once. These include every divisor of \(m\)
and every integer up to \(y\). Also \(F(m)\le W(y)\exp(2V(m))\)
by \(-\log(1-1/p)\le2/p\).

\begin{lemma}\label{lem:exceptions}
Let \(P^+(m)\) be the largest prime factor of \(m\), with \(P^+(1)=1\).
Define \(\Eset\) by
\[
 \Eset=\{1\le m\le N: V(m)>40C/L\ \text{or}\ P^+(m)\le Y\ \text{or}\ q^2\mid m\ \text{for some prime }q>Y\}.
\]
For each \(r\in\Rset\), the number of \(P\in\Pset\) for which some
\(j\le K\) has a collision at an \(m\in\Eset\) is \(o(X/\log X)\),
uniformly in \(r\).
\end{lemma}

\begin{proof}
For any \(T\ge1\) and \(\lambda=yL/2\) we have
\begin{equation}\label{eq:moment}
 \sum_{m\le T} e^{\lambda V(m)}
 \le T\prod_{y<p\le T}\left(1+\frac{e^{\lambda/p}-1}{p}\right)
 \le T\exp(\sqrt y L/2).
\end{equation}
For the first inequality expand the nonnegative factors
\(1+(e^{\lambda/p}-1)\mathbf 1_{p\mid m}\). The product \(d\) of any chosen
primes divides at most \(T/d\) of the integers. For the second inequality
use \(\log(1+x)\le x\) and \(e^x-1\le xe^x\) for \(x\ge0\).
Since \(\lambda/p<L/2\) for \(p>y\), the logarithm of the product is at most
\[
 \lambda\sum_{y<p\le T}\frac{e^{\lambda/p}}{p^2}
 \le\lambda\sqrt y\sum_{i>y}\frac{1}{(i-1)i}
 =\frac{\lambda}{\sqrt y}=\frac{\sqrt y L}{2}.
\]
Markov's inequality and \eqref{eq:moment} now give
\[
 \#\{m\le N:V(m)>40C/L\}
 \le e^{-40C\lambda/L}\sum_{m\le N}e^{\lambda V(m)}
 \le N\exp(-20Cy+\sqrt y L/2).
\]

For the second condition take \(\xi=L/(32Cy)\). Summing
\((N/m)^{1-\xi}\) over integers supported on primes up to \(Y\)
bounds the count by
\[
 N^{1-\xi}\prod_{p\le Y}(1-p^{-1+\xi})^{-1}
 \le N\exp(-31Cy+O(\sqrt y L)).
\]
By \eqref{eq:scale}, \(\xi\log N\ge (1000/32)Cy\).
Since \(\xi<1/2\), the logarithm of the product is
\(\ll Y^\xi\sum_{p\le Y}1/p\ll \sqrt y L\).
The third condition costs at most \(N\sum_{i>Y}i^{-2}\ll N/Y\).
In particular \(\#\Eset\le Ne^{-15Cy}\).

For fixed \(r,j,m\) and a fixed prefix at \(m\), equation
\eqref{eq:targets} determines at most one \(P\). To sum over prefixes,
write \(\tau_4\) for the number of ordered factorizations into four
positive integers. On prime powers \((s+1)^2\le\binom{s+3}{3}\), so
\[
 \sum_{m\le N}\tau(m)^2\le\sum_{m\le N}\tau_4(m)
 \le N\sum_{abc\le N}\frac1{abc}\le N(1+\log N)^3 .
\]
Cauchy--Schwarz bounds the number of excluded \(P\)'s by
\begin{equation}\label{eq:exc-cost}
 K\sum_{m\in\Eset}\tau(m)
 \le KN e^{-15Cy/2}(1+\log N)^{3/2}=o(X/\log X),
\end{equation}
using \(N/X\le e^{6Cy}\) and \(\log N=O(y^2/L)\).
\end{proof}

\clearpage
\step{Nonexceptional collisions}
For a collision with \(m\notin\Eset\) fix \(q=P^+(m)\), \(b=m/q\).
Then \(q>Y\), \(q\nmid b\). From \eqref{eq:coeff} and \(V(m)\le40C/L\)
we obtain
\begin{equation}\label{eq:demand}
  (r_0-1/3+o(1))L\le T_j/n<T_j/m\le\sigma(m)/m
 \le F(m)\le W(y)+O(1).
\end{equation}

\begin{lemma}\label{lem:structure}
In every such collision all removed denominators at \(m\) are at most
\(Q\), and \(G(b)\ge e^z\).
\end{lemma}

\begin{proof}
If a removed denominator exceeds \(Q\), no denominator from \(1\)
through \(Q\) contributes to \(T_j/m\). Each either fails to divide
\(m\) or was removed earlier. All occur in \(F(m)\), so
\(F(m)-T_j/m\ge H_Q=(3/8+o(1))L\), contradicting \eqref{eq:demand}
by the first inequality in \eqref{eq:margins}.

Suppose that \(\log G(b)<z\). Fewer than \(z/\log z\) primes of
\(\G\) above \(z\) divide \(b\), and none of these primes equals \(q\).
Their factors in the Euler product for \(\sigma(m)/m\) contribute
at most \(\exp(2/\log z)\). The primes above \(y\) contribute at most
\(\exp(2V(m))=1+o(1)\). Since \(u<z\), allowing all other primes
through \(y\) gives
\[
 \frac{\sigma(m)}m
 \le (1+o(1))W(z)
   \prod_{\substack{z<p\le y\\p\equiv1\ (31)}}(1-1/p)^{-1}
 =\bigl(e^\gamma(77/100)^{29/30}+o(1)\bigr)L .
\]
This contradicts the second inequality in \eqref{eq:margins}.
\end{proof}

Write \(\Wset=\{\sum_{i\in I}1/i:I\subseteq\{1,\ldots,Q\}\}\),
so \(\#\Wset\le2^Q\). For an actual collision, the reciprocal sum
\(w=v/E\in\Wset\) has \(0\le v\le EH_Q\) integral, and
\(w>0\) implies \(w\ge1/Q\). Since \(Q<q\), formula
\eqref{eq:factor} applies. In particular \(bw\) is integral.
For fixed \(j,w\), abbreviate \(J=J_j\), \(a_0=A_j\),
\(\alpha=\alpha_j(r)\). Equating the shifted sums gives
\begin{equation}\label{eq:line}
 \alpha P=\beta q+\Delta,\qquad
 \beta=\sigma(b)-bw,\qquad \Delta=\sigma(b)-S(r+1).
\end{equation}
In an actual collision \(b\mid m\), so \(\sigma(b)/b\le F(m)\).
By \eqref{eq:demand} and \(q>Y\),
\[
 \frac{\beta}{b}=\frac{T_j}{m}-\frac{\sigma(b)}{bq}
 \ge (r_0-1/3+o(1))L-\frac{F(m)}{Y}>0.
\]
Since \(bw\) is a nonnegative integer, we have
\[
 1\le\beta\le\sigma(b)
 =b\sum_{i\mid b}\frac1i\le b(1+\log b)\le b(1+\log N).
\]
We use no ordering between \(b\) and \(q\).

\section{The weighted count}\label{sec:weighted}

For \(1\le j\le K\) and \(w\in\Wset\), define \(\Cset_{j,w}\) to be
the set of \emph{distinct pairs} \((r,b)\) arising from a collision
\((r,P,j,m)\) with \(r\in\Rset_*\), \(P\in\Pset\), \(m\notin\Eset\),
\(b=m/P^+(m)\) and actual removed reciprocal sum \(w\).
We retain this existence condition when using facts about the order
of the removed divisors. The sum \(w\) alone does not encode that order.

For a pair in this set put \(g=\gcd(\alpha,\beta)\), \(h=\alpha/g\).
By \eqref{eq:line}, \(g\mid\Delta\). We have
\(bw-Jr=\Delta+\alpha-\beta\) and \(\alpha\equiv S\pmod r\).
As \(r\) is prime and \(0<S<r\), this gives
\begin{equation}\label{eq:congruences}
 g\mid bw-Jr,\qquad \gcd(g,r)=1 .
\end{equation}

\clearpage
\step{From collisions to bad pairs}
After division by \(g\), equation \eqref{eq:line} specifies one
class of \(q\bmod h\), since \(\gcd(\beta/g,h)=1\). For \(h=1\)
this imposes no restriction. Each \(q\) determines at most one \(P\).
An actual collision gives \(N/b\ge q>Y>\alpha\ge h\),
so \(N/(bh)>1\) before any enlargement of the summation range.
By \(\alpha>BZ\) and \(N=4BZX\), the number of possible \(P\)'s is at most
\begin{equation}\label{eq:qcount}
 \frac{N}{bh}+1\le\frac{2Ng}{b\alpha}\le 8X\frac gb .
\end{equation}
Let \(\Bad\) be the set of pairs \((r,P)\in\Rset_*\times\Pset\) with
at least one collision outside \(\Eset\). For each pair choose one
such collision and record \(j,w,r,b,q\). This gives the inclusion
\[
 \Bad\subseteq
 \bigcup_{j=1}^K\ \bigcup_{w\in\Wset}\,\,
 \bigcup_{(r,b)\in\Cset_{j,w}}
 \bigl(\{r\}\times
 \{P\in\Pset:\exists q\in\pr,\ q\le N/b,\ \alpha P=\beta q+\Delta\}\bigr).
\]
For fixed \(j,w\), each distinct \((r,b)\) occurs once in \(\Cset_{j,w}\)
and fixes \(\alpha,\beta,\Delta,g\). The bound \eqref{eq:qcount} already
counts all possible \(q\)'s for this pair. Different choices of \(j,w,b\)
may count the same \((r,P)\) more than once. Thus
\begin{equation*}\tag{\ref*{eq:qcount}a}\label{eq:badpairs}
 \#\Bad\le 8X
 \sum_{j=1}^K\ \sum_{w\in\Wset}
 \ \sum_{(r,b)\in\Cset_{j,w}}\frac{g}{b}.
\end{equation*}

\step{Order of summation}
Fix \(j,w\). The weight \(g/b\) makes large common divisors expensive.
For small \(b\), fixing \(b\) also fixes \(\beta\), so we can list
the possible \(g\)'s before counting \(r\). For larger \(b\),
\eqref{eq:congruences} puts \(b\) itself in a residue class when
\(w>0\). If \(g\) is too large to control its first term, we switch
to the complementary divisor \(h\) and count \(r\) again.

Put \(M_0=e^{z/1000}\) and \(k=(bw-Jr)/g\in\mathbb Z\).
Let \(S_1,\ldots,S_5\) be the contributions of the five disjoint rows
below. After the first row take \(b>Z\), and after the second take
\(w>0\). The last column gives bounds up to a common factor \(\exp(o(z))\).
The estimates \eqref{eq:taild} and \eqref{eq:taill} below supply the saving.

\medskip
\begingroup
\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.12}
\noindent
\begin{tabularx}{\linewidth}{@{}lll>{\raggedright\arraybackslash}Xl@{}}
\toprule
\textbf{Range} & \textbf{Fix} & \textbf{Count} &
\textbf{First term or exclusion} & \textbf{Bound}\\
\midrule
\(b\le Z\) & \(b,g\) & \(r\) &
The \(+1\) costs \(g/b\), with \(g\le Z(1+\log Z)\). &
\(Ze^{-z/2}\) by \eqref{eq:taill}\\
\addlinespace[5pt]
\(w=0\) & \(r\) & \(b\) &
Use \(g\le\gcd(\alpha,J)\) directly. &
\(Ze^{-z/2}\) by \eqref{eq:taill}\\
\addlinespace[5pt]
\(g\le b/M_0\) & \(r,g,d\) & \(b\) &
The cutoff \(b\ge gM_0\ge gd\ge m_0\) skips \([0,m_0)\). &
\(Ze^{-z/8000}\) by \eqref{eq:taild}\\
\addlinespace[5pt]
\(g>b/M_0,\ k\ne0\) & \(h,k\) & \(r\) &
Absorb \(+1\) using \(h<Z\). Keep it when counting \(h\) for each \(k\). &
\(Ze^{-z/4+z/900}\) by \eqref{eq:taill}\\
\addlinespace[5pt]
\(g>b/M_0,\ k=0\) & \multicolumn{2}{l}{a collision} &
\(H_j<w<H_{j+1}\) is impossible. &
\(0\) by Section~\ref{sec:diag}\\
\bottomrule
\end{tabularx}\par
\endgroup
\medskip
\noindent
In row three, \(d\mid G(b)\) is chosen below \(M_0\) and \(m_0\) is
the combined modulus for \(b\). In row four each \(r\) fixes \(b\).
Thus the sum on the left of \eqref{eq:weightclaim} is \(S_1+S_2+S_3+S_4+S_5\).

\begin{lemma}\label{lem:weighted}
For all sufficiently large \(y\), simultaneously for all \(j\le K\)
and \(w\in\Wset\),
\begin{equation}\label{eq:weightclaim}
 \sum_{(r,b)\in\Cset_{j,w}}\frac{\gcd(\alpha_j(r),\,\sigma(b)-bw)}{b}
 \le Z\exp(-z/20000).
\end{equation}
\end{lemma}

\clearpage
\step{A harmonic estimate}
Lemma~\ref{lem:structure} forces \(G(b)\ge e^z\).
We will exploit this either on \(b\) itself, on a divisor of \(G(b)\),
or on the nonzero integer \(k\).
Let \(\Pi=\prod_{p\in\G}p\). For any fixed \(\eta>0\),
\begin{align}
 \sum_{\substack{d\mid\Pi\\d\ge e^{\eta z}}}\frac1d
 &\le e^{-\eta z/2}\prod_{p\in\G}(1+p^{-1/2})
 \le \exp(-\eta z/2+o(z)), \label{eq:taild}\\
 \sum_{\substack{1\le l\le N\\G(l)\ge e^{\eta z}}}\frac1l
 &\le (1+\log N)\sum_{\substack{d\mid\Pi\\d\ge e^{\eta z}}}\frac1d
 \le \exp(-\eta z/2+o(z)). \label{eq:taill}
\end{align}
For \eqref{eq:taild}, use \(1/d\le e^{-\eta z/2}/\sqrt d\) on
the indicated range, then sum over every divisor of \(\Pi\).
The logarithm of the product is at most
\(\sum_{i\le y}i^{-1/2}=O(\sqrt y)=o(z)\).
For \eqref{eq:taill}, count each \(l\) among the multiples of
\(d=G(l)\). Their total reciprocal mass for fixed \(d\) is at most
\((1+\log N)/d\), and \(\log\log N=O(L)\).
We use only \(\eta=1,1/4000,1/2\).

The point of the split is to preserve this saving as the variable
changes. In the small-\(g\) progression, \(d\) shares few primes
with \(g\) because \(\gcd(g,d)\le G(\alpha)\). In the large-\(g\)
range, the same bound ensures that almost all the prime factors of
\(G(b)\) pass to \(k\), in the precise sense of \eqref{eq:transfer}.

\subsection{\texorpdfstring{Small \(b\)}{Small b}}\label{sec:smallb}

We now prove Lemma~\ref{lem:weighted} for fixed \(j,w\).
Take \(b\le Z\) occurring in at least one pair. Then \(\beta\) is a fixed
positive integer even as \(r\) varies. We need a bound on the
\emph{union} of possible \(g\)'s over these \(r\)'s.
Counting all divisors of \(\beta\) would discard the restriction
\eqref{eq:good}. To use it, we first remove the part of \(g\) shared
with \(\dc\). Write
\[
 g_0=\gcd(g,\dc),\quad g_1=g/g_0.
\]
As \(\dc\) divides both \(S\) and \(J\), it divides \(a_0=S-J\)
and hence \(\alpha\). Thus for each prime \(p\),
\(v_p(g_1)=\max(0,v_p(g)-v_p(\dc))\le v_p(\alpha/\dc)\).
It follows that \(g_1\mid\alpha/\dc\) and \(g_1\mid\beta\). In particular \(\omega(g_1)\le H_*= \lceil
y^{1/10}/\log 2\rceil\) by \eqref{eq:good}. Since
\(\beta\le Z(1+\log Z)\), the number of its distinct prime factors
and the largest exponent of any of them are both at most \(C'y\)
for an absolute \(C'\). An upper bound on the number of possible \(g\)'s is
\[
 \tau(\dc)\sum_{i=0}^{H_*}(1+C'y)^{2i}
 \le \exp(O(u+y^{1/10}L))=\exp(o(z)).
\]
The term indexed by \(i\) bounds the choices of \(i\) primes and
their exponents. This includes \(\beta=1\).

For every \(d\ge1\), solubility of \(d\mid a_0r+S\) implies that
\(\gcd(a_0,d)\) divides \(\gcd(a_0,S)=\dc\). The possible integers
\(r\in[Z,2Z]\) occupy one class modulo \(d/\gcd(a_0,d)\). By spacing,
their number is at most \(\lfloor Z\gcd(a_0,d)/d\rfloor+1\le Z\dc/d+1\).
Taking \(d=g\) gives, for this fixed \(b\),
\[
 \sum_{r:(r,b)\in\Cset_{j,w}}\frac gb
 \le \frac1b\sum_{\text{possible }g}(Z\dc+g)
 \le \frac Zb\exp(o(z)),
\]
where the additive term uses \(g\le\beta\le Z(1+\log Z)\).
Now \(G(b)\ge e^z\) by Lemma~\ref{lem:structure}, so
\eqref{eq:taill} with \(\eta=1\) gives \(Z\exp(-z/2+o(z))\) for this case.

\clearpage
\subsection{\texorpdfstring{The empty removal and small \(g\)}{The empty removal and small g}}\label{sec:smallg}

Henceforth \(b>Z\). If \(w=0\), then \(g\mid J\) by
\eqref{eq:congruences}. Thus \(g\le\gcd(\alpha,J)\le\exp(o(z))\)
by \eqref{eq:goodconseq}. Summing \(1/b\) by \eqref{eq:taill} with \(\eta=1\)
costs \(Z\exp(-z/2+o(z))\) over all \(r\).

Suppose \(w=v/E>0\) and first consider \(g\le b/M_0\),
where \(M_0=e^{z/1000}\). Fix \(r\) and a divisor \(g\) of \(\alpha\).
By \eqref{eq:congruences},
\[
 vb\equiv EJr\pmod g .
\]
If soluble, this gives one class modulo \(g/\gcd(g,v)\).
Since \(G(b)\ge e^z\), multiply primes of \(G(b)\) until the product
first reaches \(e^{z/4000}\). This gives a divisor \(d\) with
\[
 d\mid G(b),\qquad e^{z/4000}\le d\le y e^{z/4000}<M_0 .
\]
The choice of \(d\) depends on \(b\). Summing over all \(d\mid\Pi\)
in this range and then over admissible multiples \(b\) of \(d\)
counts every \(b\) at least once. Repetitions only increase the bound.

For fixed \(r,g,d\), the Chinese remainder theorem combines
the class modulo \(g/\gcd(g,v)\) with \(b\equiv0\pmod d\).
The intersection is either empty or one residue class modulo
\[
 m_0=\lcm\bigl(g/\gcd(g,v),d\bigr).
\]
Since \(d\mid\Pi\) is squarefree with all its prime factors in \(\G\)
and \(g\mid\alpha\), we have \(\gcd(g,d)\mid G(g)\mid G(\alpha)\).
Using \(0<v\le EH_Q\) and \eqref{eq:goodconseq} gives
\[
 \frac{g}{m_0}
 =\frac{\gcd(g,v)\gcd(g/\gcd(g,v),d)}{d}
 \le \frac{v\gcd(g,d)}{d}
 \le \frac{EH_Q\,G(\alpha)}{d}
 \le \frac{\exp(o(z))}{d}.
\]

\step{The first term of the progression}
The restriction \(g\le b/M_0\) gives
\(b\ge gM_0\ge gd\ge m_0\). We can therefore drop the entire
initial block \([0,m_0)\) before estimating the sum. For any
residue \(a\bmod m_0\),
\begin{equation}\label{eq:firstterm}
 \sum_{\substack{m_0\le b\le N\\ b\equiv a\ (m_0)}}\frac gb
 \le \frac{g}{m_0}\sum_{l=1}^{\lfloor N/m_0\rfloor}\frac1l
 \le \frac{\exp(o(z))}{d}.
\end{equation}
Indeed each interval \([lm_0,(l+1)m_0)\), \(l\ge1\), contains at most
one term, of weight at most \(g/(l m_0)\). The harmonic sum costs
at most \(1+\log N=\exp(o(z))\) by \eqref{eq:scale}.

Sum \eqref{eq:firstterm} by \eqref{eq:taild} with \(\eta=1/4000\),
then over at most \(\tau(\alpha)\le\exp(o(z))\) divisors \(g\)
and \(O(Z)\) choices of \(r\). This costs \(Z\exp(-z/8000+o(z))\).

\clearpage
\subsection{\texorpdfstring{Large \(g\) and the complementary divisor}{Large g and the complementary divisor}}\label{sec:largeg}

It remains to treat \(b>Z\), \(w>0\), \(g>b/M_0\).
Here \(\beta\) may share too much with \(\alpha\) for the previous
progression in \(b\) to be useful. Switch to
\[
 h=\alpha/g,\qquad k=(bw-Jr)/g\in\mathbb Z,\qquad \lambda=J/a_0 .
\]
These are defined for each pair \((r,b)\) by \eqref{eq:congruences}.
For fixed \(j\) the number \(\lambda\) is independent of \(r,b\).
By \(1\le H_j\le H_K\) and \eqref{eq:abund},
\(1/L\ll\lambda<1\). We have the identities and bounds
\begin{align}
 hwb&=(hJ+ka_0)r+kS,\qquad h\mid a_0r+S, \label{eq:hline}\\
 0<k+\lambda h&=\frac{bw+\lambda S}{g}\le W_0:=e^{z/900},
       \qquad h\le e^{2Cy}<Z . \label{eq:strip}
\end{align}
Indeed \(b/g<M_0\), \(g>Z/M_0\), \(w\le H_Q\), and \(S\le e^{Cy}\).
Thus the middle expression is bounded by
\(M_0(H_Q+S/Z)\le W_0\), and \(h\le 3SM_0\le e^{2Cy}\).

\step{Counting the auxiliary prime}
For given \(h,k\), \eqref{eq:hline} allows at most
\(Z\dc/h+1\le 2Z\dc/h\) integers \(r\), by the linear congruence
bound of Section~\ref{sec:smallb}. Each determines at most one \(b\)
since \(hw>0\). We will need the factor \(1/h\) when we sum over \(k\).

\step{Transferring the prime divisors}
Suppose first that \(k\ne0\). If \(p\mid G(b)\), then \(p>u>Q\)
and \(p\mid B\). Thus \(p\nmid E\), so \(p\) divides both integers
\(bw=bv/E\) and \(J=B(EH_j)/E\). Since \(G(b)\) is squarefree,
\begin{equation}\label{eq:transfer}
 G(b)\mid gk,\qquad
 G(k)\ge G(b)/G(g)\ge e^{z-o(z)} .
\end{equation}
For the last inequality use \(G(g)\le G(\alpha)\) and
\eqref{eq:goodconseq}. In particular \(|k|\ge e^{z/2}>W_0\).
As \(h,\lambda>0\), \eqref{eq:strip} precludes positive \(k\).
Write \(k=-s\). Then
\[
 e^{z/2}\le G(s)\le s<\lambda h<h\le e^{2Cy}<N,\qquad
 \frac{s}{\lambda}<h\le\frac{s+W_0}{\lambda}.
\]
\step{Summing over \(h\) for fixed \(k\)}
For a fixed \(s\), the interval for \(h\) has length \(W_0/\lambda\).
It contains at most \(1+W_0/\lambda\ll LW_0\) integers, each
satisfying \(1/h\le1/s\). Thus its total weight is \(O(LW_0/s)\).
Writing \(N_\times\) for the number of pairs \((r,b)\) in this case gives
\begin{align*}
 N_\times&\le \sum_{\substack{1\le s\le N\\G(s)\ge e^{z/2}}}
       \ \sum_{s/\lambda<h\le (s+W_0)/\lambda}
       \frac{2Z\dc}{h}\\
 &\ll Z\dc LW_0
      \sum_{\substack{1\le s\le N\\G(s)\ge e^{z/2}}}\frac1s
 \le Z\exp\bigl(-z/4+z/900+o(z)\bigr)
\end{align*}
by \eqref{eq:taill}. In the first line we use the bound \(2Z\dc/h\)
for feasible \(h\le e^{2Cy}\) and then extend the sum by positive
terms. The weight \(g/b\le\beta/b\le1+\log N\) costs \(\exp(o(z))\).

\clearpage
\subsection{\texorpdfstring{The case \(k=0\)}{The case k = 0}}\label{sec:diag}

We will force \(m=B'rP\) with \(B'<B\) and \(\sigma(B')=S\).
The first \(j+1\) divisors of \(m\) will then rule out the required deletion.

We are still in the range \(g>Z/M_0\), \(w>0\).
Here \(bw=Jr\), or \(bv=EJr\). The integer \(v\) satisfies
\(0<v\le EH_Q=\exp(O(Q))<r\). Since \(r\) is prime, \(r\mid b\).
Define the positive integer \(B'=b/r\). Then
\begin{equation}\label{eq:diag}
 B'w=J,\qquad B'v=B(EH_j),\qquad B'\le JQ<r ,
\end{equation}
using \(w\ge1/Q\). Thus \(\gcd(B',r)=1\). With
\(D=\sigma(B')-S\), multiplicativity gives
\[
 \Delta=D(r+1),\qquad S\Delta-\alpha D=JrD .
\]
As \(g\) divides both \(\Delta\) and \(\alpha\), and \((g,r)=1\),
we get \(g\mid JD\). Now \(J<S\le e^{Cy}\) and
\(\sigma(B')\le JQ(1+\log(JQ))\), so \(|JD|<e^{3Cy}<Z/M_0\).
If \(D\ne0\), then \(J>0\) gives \(g\le |JD|<Z/M_0<g\).
Thus \(D=0\), so
\[
 \sigma(B')=S,\qquad
 \beta=\sigma(B')(r+1)-Jr=\alpha,\qquad \Delta=0 .
\]
Since \(\alpha>0\), equation \eqref{eq:line} yields \(q=P\).
The strict inequality \(m=B'rP<BrP=n\) now gives \(B'<B\).

It remains to rule out a smaller factor \(B'\) with the same
total divisor sum. Here the arithmetic of \(w\) matters.
Every prime dividing \(B'\) but not \(B\) exceeds \(u\), since \(B\)
contains all smaller primes. By \(B'v=B(EH_j)\), each such prime
divides the integer \(EH_j\). There are at most
\(\log(EH_j)/\log 2=O(Q)\) of them, each contributing \(O(1/u)\)
to the logarithm of the Euler product. Define \(F'=\prod_{p\mid BB'}(1-1/p)^{-1}\).
By \eqref{eq:abund} we have
\begin{equation}\label{eq:tight}
 R<\frac{B}{B'}R=\frac{\sigma(B')}{B'}
 \le F'\le W_B\exp(O(Q/u))=R\bigl(1+O(y^{-3/8})\bigr).
\end{equation}
If some \(i\le K+1\) did not divide \(B'\), all allowed multiples
of \(i\) would be absent from \(\sigma(B')/B'\). Multiplication by
\(i\) maps the denominators of \(F'\) bijectively to these multiples
since \(i\mid B\). This would give
\[
 R<\frac{\sigma(B')}{B'}\le F'(1-1/i)
 \le R\bigl(1+O(y^{-3/8})\bigr)\bigl(1-1/(K+1)\bigr)<R
\]
for large \(y\), since \(y^{-3/8}=o(1/K)\).
Hence every \(i\le K+1\) divides \(B'\).
Also \eqref{eq:tight} and \eqref{eq:diag} give
\[
 0<w-H_j=(B/B'-1)H_j\ll y^{-3/8}L=o(1/(K+1)).
\]
In particular \(w-H_j<1/(K+1)\le 1/(j+1)\) uniformly in \(j\).
This places \(w\) strictly between \(H_j\) and \(H_{j+1}\).

Return to the actual collision at \(m=B'rP\). Every \(1\le i\le j+1\le K+1\)
divides \(B'\), hence also \(m\). These are the smallest \(j+1\)
positive integers, so the first \(j+1\) denominators are exactly \(1,\ldots,j+1\).
Removing at most \(j\) gives a reciprocal sum at most \(H_j\), and
removing at least \(j+1\) gives at least \(H_{j+1}\). Neither is possible for
the actual \(w\).

\clearpage
\step{Combining the ranges}
The diagonal contributes \(S_5=0\). Adding the other four bounds gives
\[
 S_1+S_2+S_3+S_4\le Z\bigl(2e^{-z/2}+e^{-z/8000}+e^{-z/4+z/900}\bigr)\exp(\mathcal L),
\]
where \(\mathcal L=O(u+Q+y^{1/10}L+\sqrt y+L)=o(z)\) uniformly in
the allowed \(X,j,w\). Indeed \(\dc\), \(EH_Q\) and the enumeration
of divisors cost \(O(u+Q+y^{1/10}L)\) on the logarithmic scale.
The product in \eqref{eq:taild} costs \(O(\sqrt y)\), and powers of
\(y\) or \(\log N\) cost \(O(L)\) by \eqref{eq:scale}. The total is at
most \(Z e^{-z/20000}\) for large \(y\), proving
Lemma~\ref{lem:weighted}.\hfill\(\square\)

\section{Counting distinct witnesses}\label{sec:end}

The prime number theorem and Lemma~\ref{lem:good} give
\[
 \#\Rset_* \sim (2-\sqrt2)\frac Z{\log Z},\qquad
 \#\Pset \sim (2-\sqrt2)\frac X{\log X}.
\]
We discard a pair \((r,P)\) if \emph{any} of its \(K\) targets
has an earlier occurrence. Summing \eqref{eq:exc-cost} over
\(r\in\Rset_*\) excludes \(o(ZX/(\log Z\log X))\) pairs.
For the nonexceptional collisions, \eqref{eq:badpairs} and
\eqref{eq:weightclaim} give the full cost of the union over \(j,w\).
Since \(\#\Wset\le2^Q\), we have
\[
 \frac{\#\Bad}{ZX/(\log Z\log X)}
 \le 8K2^Q(\log Z)(\log X)e^{-z/20000}
 =\exp\bigl(-z/20000+O(Q+L)\bigr)=o(1).
\]
Here \(\log K+\log\log Z+\log\log X=O(L)\) uniformly by
\eqref{eq:scale}, and \(Q+L=o(z)\). Consequently almost every prime
pair retains \emph{all} \(K\) targets and gives \(a(BrP)\ge K\).

As \(2Z<\sqrt2 X\), unique factorization of
\(n/B=rP\) recovers which prime is \(r\) and which is \(P\).
Thus the count of surviving pairs is a count of distinct integers.
In particular, for large \(y\) it is at least
\begin{equation}\label{eq:survive}
 \kappa\,\frac{ZX}{\log Z\log X},\qquad
 \kappa=\tfrac12(2-\sqrt2)^2 .
\end{equation}

\step{Fitting a prescribed interval}
Take any sufficiently large real \(t\) and set
\[
 y=\left\lfloor\frac{\Lambda(t)}{100C}\right\rfloor,\qquad
 X=\frac{t}{4BZ},
\]
forming \(B,Z\) from this \(y\). Here \(L\sim\tfrac12\log\log t\) and
\(\log(4BZ)=O(y)=o(\log t)\). In particular
\[
 \frac{\log X}{\log t}\longrightarrow1,\qquad
 \frac{C^2 y^2}{L}\sim \frac{\log t\,\log\log t}{10^4 L}
 \sim\frac{\log t}{5000}.
\]
Thus \(\log X/(C^2y^2/L)\to5000\), strictly between the two constants
in \eqref{eq:scale}. We have \(N=t\), and the two prime intervals give
\(t/2=2BZX<n\le4BZX=t\).
By \eqref{eq:survive} the number of distinct witnesses is at least
\[
 \frac{\kappa t}{4B\log Z\log X}
 \ge t\exp(-Cy-O(L))\ge t\exp(-2Cy).
\]
Indeed \(\log B\le Cy\), while the logarithm of the two logarithmic
factors is \(O(L)\). Finally \(2Cy\le\Lambda(t)\) and
\(K\sim(100C)^{-1/3}\Lambda(t)^{1/3}\).
Since \(\Lambda(t)^{1/3}=(\log t\,\log\log t)^{1/6}\), this proves
Theorem~\ref{thm:main} and its corollary.\hfill\(\square\)

\clearpage
\markboth{Contributions and references}{}
\pdfbookmark[1]{Contributions and checks}{contributions}
\section*{Contributions and checks}

\step{Authorship and AI use}
Wen Zhang selected the question, set the quantitative goals and
coordinated the preparation and checking of the manuscript.
OpenAI Codex developed the two-prime argument, generated the proof
and drafted and revised the manuscript. The text is primarily
AI-generated.

\step{Self-checks}
Codex checked its own collision counts, including the first term in
each arithmetic progression, the diagonal case and the passage from
prime pairs to distinct witnesses. It also checked the exponent and
the dependence on the real endpoint \(t\). Finite arithmetic tests
covered individual identities and counting steps.

\step{Comparison of drafts}
Codex checked the initial changes in exposition and compared the
first signed version with the anonymous manuscript. It also compared
this revision with the anonymous manuscript. The theorem, corollary,
five lemma statements and all 28 numbered formulas are unchanged.

\step{Independent AI reviews}
Opus and Carbon independently reviewed the anonymous main manuscript.
Both reported finding no substantive gap in the parts they checked.
Their reports prompted clarifications of the collision count, the
first term in the progression sum and the diagonal argument. The
reviews did not cover these revisions, the added related work or
the separate one-prime supplement.

\step{Verification status}
There has been no human peer review. Codex formalized the full interval
theorem in a separate Lean development, and the Lean kernel checked
the proof. This formalization does not cover the one-prime supplement.
The separate acceptance by the
\href{https://www.goldbach.tech/problems/erdos/api/records?before=1797077734596425-2&view=summary}{Goldbach Research Desk}
applies only to the earlier unboundedness theorem in~\cite{Zhang}.

\medskip
\pdfbookmark[1]{References}{references}
\renewcommand{\refname}{References}
\begingroup
\renewcommand{\markboth}[2]{}

\endgroup

\end{document}